\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={Sharp Wasserstein-1 rates for bounded martingale differences},
  pdfauthor={Zhenyu Sun}
}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\N}{\mathcal N}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dt}{\,\frac{\mathrm dt}{t}}
\newcommand{\1}{\mathbf 1}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\D}{\mathcal D}
\newcommand{\Hh}{\mathcal H}
\newcommand{\br}{\langle S\rangle}

\title{Sharp Wasserstein-1 rates\\for bounded martingale differences}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let~$S_n$ be a sum of~$n$ real martingale differences bounded in absolute value by a fixed~$C>1$, with total predictable variance~$n$. The supremum of the Wasserstein-1 distance from~$S_n/\sqrt n$ to the standard normal law is asymptotic to~$\kappa C\sqrt{(\log n)/n}$. If each conditional variance is one, the coefficient becomes~$\kappa(C-C^{-1})$. We characterize~$\kappa$ by a periodic variational problem for the heat semigroup and show that~$0.1120<\kappa<0.1330$. A bounded heat potential controls the accumulated error across variance scales. For the matching lower bound we choose the sign of each conditional third moment using a single Lipschitz test. We also give estimates uniform in~$C$ and determine how nonuniform bounds on the conditional third moments affect the rate. Under a conditional third absolute moment bound, the same square root of the logarithm suffices, with an additional term for fluctuations of the predictable variance.
\end{abstract}

\tableofcontents

\section{The extremal problem}

We study the largest possible error in the martingale central limit theorem for bounded increments and fixed total predictable variance. In Wasserstein-1 distance, prescribing unit conditional variances changes the leading constant. The order of the error is the same under both constraints for any fixed jump bound greater than one.

For integrable real random variables~$U,V$, we use the dual form of the Wasserstein-1 distance between their laws,
\begin{equation*}
 W_1(U,V)=\sup_{\Lip(f)\le1}\big|\E f(U)-\E f(V)\big|\,.
\end{equation*}
Let~$G\sim\N(0,1)$ and write~$\E_{i-1}$ for conditional expectation given~$\mathcal F_{i-1}$. For~$C\ge1$ let~$R_n(C)$ be the supremum of~$W_1(S_n/\sqrt n,G)$ over all filtered probability spaces and all real martingale difference sequences~$(\xi_i,\mathcal F_i)_{i=1}^n$ satisfying
\begin{equation}\label{original}
 S_k=\sum_{i\le k}\xi_i,\qquad |\xi_i|\le C,\qquad
 \br_n=\sum_{i=1}^n \E_{i-1}\xi_i^2=n\quad\text{a.s.}
\end{equation}
Write~$R_n^{\mathrm{unit}}(C)$ for the supremum under the additional restriction~$\E_{i-1}\xi_i^2=1$ for every~$i$. The laws and filtrations may depend on~$n$. All conditional constraints hold almost surely. Logarithms are natural unless a base is indicated.

\begin{theorem}[Fixed jump bound]\label{fixed}
There is a universal constant~$\kappa$ with~$0.1120<\kappa<0.1330$ such that for every fixed~$C>1$,
\begin{equation}\label{limits}
 \lim_{n\to\infty}\sqrt{\frac{n}{\log n}}\,R_n(C)=C\kappa,\qquad
 \lim_{n\to\infty}\sqrt{\frac{n}{\log n}}\,R_n^{\mathrm{unit}}(C)
 =(C-C^{-1})\kappa\,.
\end{equation}
For~$C=1$, both~$R_n(1)$ and~$R_n^{\mathrm{unit}}(1)$ have order~$n^{-1/2}$.
\end{theorem}

Guo~\cite[Section~6, Question~1 of the preprint]{Guo} asks whether the factor~$\log n$ in the~$O(n^{-1/2}\log n)$ bound for bounded martingale differences is necessary. For fixed~$C>1$ and~$\br_n=n$, Theorem~\ref{fixed} shows that the worst error exceeds the~$n^{-1/2}$ scale by a factor of order~$\sqrt{\log n}$. In Kolmogorov distance the full logarithmic factor occurs even for bounded differences with unit conditional variances, as Bolthausen's example shows~\cite[Example~2]{B}.

Under~\eqref{original}, the conditional third absolute moment satisfies~$\E_{i-1}|\xi_i|^3\le C\E_{i-1}\xi_i^2$. In this setting the bounds of R\"ollin~\cite[Corollary~2.3 of the preprint]{Rollin} and of Fan and Su~\cite[Corollary~2.6(ii) of the preprint]{FS} give~$O_C(n^{-1/2}\log n)$ in~$W_1$. Theorem~\ref{thirdthm} reduces the logarithmic factor to its square root under this moment condition and includes a separate term for fluctuations of the bracket. For multivariate bounds in~$p$-Wasserstein distance, see Fang, Koike and Su~\cite{FKS} and Bonis~\cite{Bonis}.

\paragraph{Uniform estimates.}
To allow~$C$ to vary with~$n$, rescale the increments so that their absolute values are at most one. For~$0<T\le n$, put
\begin{equation*}
 \D_n(T)=\sup W_1(L_n,\sqrt T G),\qquad
 L_k=\sum_{i\le k}X_i\,.
\end{equation*}
The supremum runs over adapted real increments satisfying
\begin{equation*}
 |X_i|\le1,\qquad
 \E_{i-1}X_i=0,\quad \sum_{i=1}^n v_i=T,\quad v_i=\E_{i-1}X_i^2\,.
\end{equation*}
Let~$\D_n^{\mathrm{eq}}(T)$ denote the supremum with~$v_i=T/n$ at every step. Taking~$X_i=\xi_i/C$ and~$T=n/C^2$ gives
\begin{equation}\label{scaling}
 R_n(C)=\D_n(T)/\sqrt T,\qquad
 R_n^{\mathrm{unit}}(C)=\D_n^{\mathrm{eq}}(T)/\sqrt T\,.
\end{equation}

\begin{theorem}[Uniform estimates]\label{uniform}
For~$0<T\le n$, put~$M=\min(T,n-T)$. With absolute comparison constants,
\begin{equation}\label{order}
 \D_n(T)\asymp \min\{\sqrt T,\sqrt{1+\log(1+M)}\}\,.
\end{equation}
Along every sequence with~$M\to\infty$,
\begin{equation}\label{asym}
 \D_n(T)=(\kappa+o(1))\sqrt{\log M}\,.
\end{equation}
If~$p=T/n\in(0,1)$ is fixed and~$n\to\infty$, then
\begin{equation*}
 \D_n^{\mathrm{eq}}(T)=\big((1-p)\kappa+o(1)\big)\sqrt{\log T}\,.
\end{equation*}
\end{theorem}

The parameter~$M$ reflects two restrictions on the conditional third moments. At conditional variance~$v$, the sharp bound is~$|\E_{i-1}X_i^3|\le v(1-v)$. Thus both the total variance~$T$ and the unused variance~$n-T$ bound the sum of these magnitudes. With equal variances the ratio of this maximum to the variance is always~$1-p$. With a free allocation, small variances near the terminal time make the ratio close to one.

For example, if~$C=1+\lambda/n$ with fixed~$\lambda>0$, then~$n-T\to2\lambda$. Equations~\eqref{scaling} and~\eqref{order} give~$R_n(C)\asymp_\lambda n^{-1/2}$ in this regime. The asymptotic formula for fixed~$C>1$ in~\eqref{limits} is therefore not uniform as~$C$ decreases to one.

\paragraph{The leading constant.}
Let~$P_th(x)=\E h(x+\sqrt tG)$ on~$\R$ or on~$\T=\R/\mathbb Z$. We use Lebesgue measure on~$\R$ and normalized Lebesgue measure on~$\T$. Set~$K_t=t\partial_{xx}P_t$. For integers~$b\ge1$ put
\begin{equation}\label{kappa}
 B_b=\sup_{|a|\le1}
 \left\|\int_{4^{-b}}^1 K_t a_t\dt\right\|_{L^2(\T)}^2,\qquad
 \beta=\sup_{b\ge1}\frac{B_b}{b\log 4},\qquad
 \kappa=\frac16\sqrt{\frac{2\beta}{\pi}}\,.
\end{equation}
Here~$a_t(x)=a(t,x)$ ranges over jointly measurable real functions with~$|a|\le1$. In Section~\ref{harmonic} we show that~$B_b/(b\log 4)$ converges to~$\beta$. We do not know a closed form for~$\beta$.

\paragraph{Proof strategy.}
The heat equation cancels the second-order term in a Taylor expansion along the predictable variance process. The leading error pairs each conditional third moment with the third derivative of the smoothed test. A quadratic estimate for this derivative gives the upper bound in Section~\ref{heat}. A lacunary cosine sum supplies one test that detects many scales at once, yielding the matching order in Section~\ref{lacunary}.

To find the exact constant, Section~\ref{comparison} replaces the partial sums in the leading term by Gaussian variables. Section~\ref{harmonic} then uses duality and a dyadic martingale to pass from the periodic~$L^2$ problem in~\eqref{kappa} to the absolute first moment that determines the error. Corollary~\ref{onepath} gives a single sequence for each limit along dyadic times. Theorem~\ref{skewprofile} treats nonuniform third moment bounds. Section~\ref{third} estimates the Taylor remainder without fourth moments.

Throughout, $K$ denotes a positive absolute constant that may change from line to line. Subscripts on constants indicate parameter dependence.

\section{Heat flow along the variance clock}\label{heat}

A Taylor expansion isolates the conditional third moments. Estimating the third derivative of the smoothed test separately at each step would give a logarithmic bound. We control the sum of its squares with a weight determined by the remaining variance.

For a 1-Lipschitz test~$f$, write~$g=f'$ almost everywhere and~$u(t,x)=P_tg(x)$. Conversely, every real Borel~$g$ bounded by one is realized by~$f(x)=\int_0^x g(y)\dd y$. We have~$(P_tf)'=u$ and
\begin{equation}\label{smooth}
 \partial_t u=\tfrac12 u_{xx},\qquad
 \|\partial_x^j u(t,\cdot)\|_\infty\le\sqrt{j!}\,t^{-j/2}
 \quad(j\ge0)\,.
\end{equation}
Indeed, differentiating the Gaussian density gives the~$j$th probabilists' Hermite polynomial, of Gaussian~$L^2$ norm~$\sqrt{j!}$.

Let~$V_i=\sum_{k\le i}v_k$ and~$V_0=L_0=0$. Write
\begin{equation*}
 t_i=1+T-V_i,\qquad m_i=\E_{i-1}X_i^3\,.
\end{equation*}
The extra unit of variance keeps the test smooth through the last step. Both~$t_i$ and~$t_{i-1}=t_i+v_i$ are~$\mathcal F_{i-1}$-measurable. Since~$v_i\le1\le t_i$, every~$t\in[t_i,t_{i-1}]$ satisfies~$t\le2t_i$. Thus, for~$r>1$, we have the pathwise bound
\begin{equation}\label{partition}
 \sum_i v_i t_i^{-r}\le 2^r\int_1^{1+T}t^{-r}\dd t\le\frac{2^r}{r-1}\,.
\end{equation}

\begin{lemma}[Expansion and energy]\label{expand}
Uniformly over the tests and arrays defining~$\D_n(T)$,
\begin{align}
 \E f(L_n)-\E f(\sqrt T G)
   &=\frac16\E\sum_i m_i u_{xx}(t_i,L_{i-1})+O(1)\,,\label{taylor}\\
 \E\sum_i v_i t_i |u_{xx}(t_i,L_{i-1})|^2&\le K\,.\label{energy}
\end{align}
Both estimates hold with constants depending on~$A$ if~$|X_i|\le A$ for~$A\ge1$, provided that~$v_i\le1$ and~$\sum_i v_i=T$ almost surely.
\end{lemma}

\begin{proof}
We telescope~$P_{t_i}f(L_i)$. Set~$x=L_{i-1}$ and~$t=t_i$. A third-order expansion in space and a first-order expansion in time give
\begin{equation*}
 \E_{i-1}P_tf(x+X_i)-P_{t+v_i}f(x)
 =\tfrac16m_i u_{xx}(t,x)+O_A(v_i t^{-3/2})\,.
\end{equation*}
The conditional mean is zero, and the quadratic term cancels the time derivative by the heat equation. The fourth spatial and second time derivatives of~$P_tf$ are bounded by~$Kt^{-3/2}$. Since~$\E_{i-1}X_i^4\le A^2v_i$ and~$v_i^2\le v_i$, the remainders sum to~$O_A(1)$ by~\eqref{partition}. Removing the extra Gaussian at each endpoint costs at most~$2\E|G|$ in total, proving~\eqref{taylor}.

To obtain~\eqref{energy}, consider the potential and the operator
\begin{equation*}
 F=u^2+t u_x^2,\qquad \mathcal L=\tfrac12\partial_{xx}-\partial_t\,.
\end{equation*}
Bessel's inequality for~$1,G$ in Gaussian~$L^2$, applied to~$g(x+\sqrt tG)$, gives~$0\le F\le1$ since~$\sqrt t\,u_x=\E[Gg(x+\sqrt tG)]$. The heat equation implies
\begin{equation}\label{potential}
 \mathcal L F=u_x^2+t u_{xx}^2-u_x^2=t u_{xx}^2\,.
\end{equation}
For a smooth function~$J$, the same expansion to second order in space gives
\begin{align}
 \E_{i-1}J(t,x+X_i)-J(t+v_i,x)
 &=v_i\mathcal L J(t,x)+e_i\,,\nonumber\\
 |e_i|&\le \tfrac16\E_{i-1}|X_i|^3\|J_{xxx}(t,\cdot)\|_\infty
 +\tfrac12v_i^2\sup_{s\ge t}\|J_{tt}(s,\cdot)\|_\infty\,.\label{JT}
\end{align}
By~\eqref{smooth}, the two derivative bounds for~$F$ are~$Kt^{-3/2}$ and~$Kt^{-2}$, respectively. Since~$\E_{i-1}|X_i|^3\le A v_i$, the errors again sum to~$O_A(1)$. Telescoping~$F(t_i,L_i)$ and using~\eqref{potential} proves~\eqref{energy}.
\end{proof}

\paragraph{The conditional third moment.}
We now return to~$|X_i|\le1$. The sharp bound is
\begin{equation}\label{skew}
 |m_i|\le v_i(1-v_i)\,.
\end{equation}
Taking conditional expectations of~$(1-X_i)(X_i+v_i)^2\ge0$ gives one side, and replacing~$X_i$ by~$-X_i$ gives the other. For~$0<v\le1$, the two-point law
\begin{equation}\label{coin}
 \Pp(Y_v=1)=\frac{v}{1+v},\qquad
 \Pp(Y_v=-v)=\frac{1}{1+v}
\end{equation}
has mean zero, variance~$v$ and third moment~$v(1-v)$. Given the past, multiplying a fresh copy of~$Y_v$ by a predictable sign realizes either extreme.

\paragraph{A bound in terms of the third moments.}
Suppose~$\sum_i|m_i|\le B$ almost surely for a deterministic~$B$. On each interval~$[t_i,t_{i-1})$ of positive length put~$w(t)=|m_i|/v_i$. Then~$0\le w\le1$ and~$\int_1^{1+T}w(t)\dd t\le B$. Since~$t\le 2t_i$ on this interval,
\begin{equation}\label{budget}
 \sum_{i:v_i>0}\frac{m_i^2}{v_it_i}
 \le\sum_i\frac{|m_i|}{t_i}
 \le2\int_1^{1+T}\frac{w(t)}{t}\dd t\le 2\log(1+B)\,.
\end{equation}
The last inequality follows by placing the available mass as far to the left as possible, since~$1/t$ decreases. Cauchy--Schwarz applied to~\eqref{taylor} with weights~$v_i t_i$, followed by~\eqref{energy} and~\eqref{budget}, gives
\begin{equation}\label{budgetW}
 W_1(L_n,\sqrt T G)\le K\sqrt{1+\log(1+B)}\,.
\end{equation}
By~\eqref{skew} we may take~$B=M$, since
\begin{equation*}
 \sum_i |m_i|\le\sum_i v_i(1-v_i)
 \le\min\Big\{\sum_i v_i,\sum_i(1-v_i)\Big\}=M\,.
\end{equation*}
The second moments also give~$W_1(L_n,\sqrt T G)\le2\sqrt T$. This proves the upper bound in~\eqref{order}. If every~$m_i$ vanishes,~\eqref{taylor} gives an absolute constant bound even without conditional symmetry.

\section{A single test at many scales}\label{lacunary}

For a lower bound we can choose the sign of each conditional third moment to agree with the sign of~$u_{xx}$ at the current position. The remaining problem is to choose one test whose smoothed derivative has large curvature at many different times.

\paragraph{A lacunary cosine sum.}
Write~$\langle h\rangle_P=P^{-1}\int_0^P h(x)\dd x$. Let the finitely many frequencies~$\lambda_j$ be distinct nonnegative integer powers of four times~$2\pi/P$. For real coefficients~$b_j$, set
\begin{equation*}
 h(x)=\sum_j b_j\cos(\lambda_j x),\quad g=\sgn h,\quad
 c_j=\langle g\cos(\lambda_j\,\cdot)\rangle_P\,,
\end{equation*}
where~$\sgn(0)=1$ throughout. Then
\begin{equation}\label{lacun}
 \sum_j |b_j|\,|c_j|\ge\langle |h|\rangle_P
 \ge\frac{1}{\sqrt6}\Big(\sum_j b_j^2\Big)^{1/2}\,.
\end{equation}
Indeed, orthogonality gives~$\langle h^2\rangle_P=\tfrac12\sum_j b_j^2$. In a vanishing signed sum of four frequencies, the largest frequency must occur with both signs, since three smaller ones cannot balance it. Counting the three pairings and correcting for repeated indices gives
\begin{equation*}
 \langle h^4\rangle_P=\frac34\Big(\sum_j b_j^2\Big)^2-\frac38\sum_j b_j^4\,.
\end{equation*}
Now use~$\langle gh\rangle_P=\langle |h|\rangle_P$ and interpolate~$L^2$ between~$L^1$ and~$L^4$ to obtain~\eqref{lacun}.

Testing~$u_{xx}$ against the~$j$th cosine and using the Fourier multiplier of~$P_t$ gives
\begin{equation}\label{Fourierlower}
 \langle |u_{xx}(t,\cdot)|\rangle_P
 \ge \lambda_j^2 e^{-t\lambda_j^2/2}|c_j|\,.
\end{equation}
We will also use the following consequence of periodicity. If~$s\ge cP^2$ for some~$c>0$ and~$H$ is nonnegative and~$P$-periodic, then~$\E H(\sqrt sG)\ge k_c\langle H\rangle_P$ for a constant~$k_c>0$. Indeed, the Gaussian density is bounded below by a positive multiple of~$1/\sqrt s$ on~$[-\sqrt s-P,\sqrt s+P]$, with the multiple depending only on~$c$. This interval contains at least~$\sqrt s/P$ full periods.

\begin{proof}[Proof of the lower bound in~\eqref{order}]
Throughout, a symmetric step of variance~$s$ means~$\sqrt s$ times a fresh fair sign. First take~$r=\lceil T\rceil$ such steps of size~$d=\sqrt{T/r}$, followed by zeros. The sum lies in~$rd+2d\mathbb Z$. The~$1$-Lipschitz test~$(d/\pi)\cos(\pi(x-rd)/d)$ gives a discrepancy of at least~$d(1-e^{-\pi^2r/2})/\pi$. This is bounded below by an absolute constant times~$\min(1,\sqrt T)$, which suffices for bounded~$M$.

Suppose next that~$m=\lfloor M\rfloor$ is large. Choose~$P=\sqrt m$ and~$\lambda_j=2\pi4^j/P$ for all~$j\ge0$ with~$d_j=\lambda_j^{-2}\ge\sqrt m$. There are~$q\asymp\log m$ such indices. Take~$b_j=1$, let~$g$ be the sign of the resulting cosine sum and put~$f(x)=\int_0^x g(y)\dd y$.

Use~$n-m$ symmetric steps of variance~$(T-m/2)/(n-m)\in[0,1]$. For the last~$m$ steps take independent copies~$Y_{1/2,i}$ of the variable in~\eqref{coin}, independent of the initial steps, and put
\begin{equation}\label{adapt}
 X_i=\sgn\big(u_{xx}(t_i,L_{i-1})\big)Y_{1/2,i},\qquad
 t_i=1+(n-i)/2\,.
\end{equation}
The multiplier is predictable. We have~$m_i=0$ for~$i\le n-m$ and~$|m_i|=1/4$ thereafter. Thus the discrepancy~$\E f(L_n)-\E f(\sqrt T G)$ in~\eqref{taylor} equals
\begin{equation}\label{positive}
 \frac1{24}\sum_{i>n-m}\E|u_{xx}(t_i,L_{i-1})|+O(1)\,.
\end{equation}

Keep only the disjoint bands~$d_j\le t_i\le2d_j$. Since~$2d_0=m/(2\pi^2)$, each band lies within the final~$m$ steps and contains at least~$d_j$ indices for large~$m$. For each retained index the partial sum~$L_{i-1}$ has deterministic predictable variance~$s_i=T+1/2-t_i\ge m/2$ and~$\sum_{k<i}|m_k|\le m$. By~\eqref{budgetW} and~$\Lip(|u_{xx}(t,\cdot)|)\le Kt^{-3/2}$, replacing these partial sums by~$\sqrt{s_i}G$ changes the sum by at most
\begin{equation*}
 K\sqrt{1+\log(1+m)}\sum_{t_i\ge\sqrt m,\ i>n-m}t_i^{-3/2}
 \le K\sqrt{1+\log(1+m)}\,m^{-1/4}=o(1)\,.
\end{equation*}
On the~$j$th band,~\eqref{Fourierlower} and the Gaussian averaging estimate give a contribution of at least~$k|c_j|/d_j$ per term for an absolute~$k>0$. Summing the bands in~\eqref{positive} and using~\eqref{lacun} gives a lower bound of~$k'\sqrt q-O(1)$, as required.
\end{proof}

\paragraph{Unit conditional variances.}
For fixed~$C>1$ the same test gives the sharp order directly in~\eqref{original}. Take~$P=\sqrt n$, keep~$d_j\ge\sqrt n$, and use~$t_i=1+n-i$. At every step multiply a fresh variable taking the values~$C,-1/C$ with probabilities~$1/(1+C^2),C^2/(1+C^2)$ by~$\sgn u_{xx}(t_i,S_{i-1})$. Before multiplication the variable has variance one and third moment~$C-C^{-1}$. The partial sum~$S_{i-1}$ has variance~$n-t_i$. Its unscaled~$W_1$ error is~$O_C(\sqrt{\log(2+n)})$ by~\eqref{budgetW} applied after division by~$C$. Each band contains at least~$d_j/2$ indices. The preceding argument and Lemma~\ref{expand} with~$A=C$ therefore give
\begin{equation*}
 W_1(S_n,\sqrt nG)\ge k(C-C^{-1})\sqrt{\log n}-O_C(1)\,.
\end{equation*}

\section{Gaussian approximation at a predictable variance level}\label{comparison}

To compute the leading constant we must optimize over a single test at all remaining variance levels. For~$1\le A\le T$ define
\begin{equation}\label{functional}
 \Hh(T,A)=\sup_{\|g\|_\infty\le1}
 \int_1^A \E|\partial_{xx}P_tg(\sqrt T G)|\dd t\,.
\end{equation}
The supremum is over real Borel functions on~$\R$. To approximate the partial sums by a Gaussian of variance~$T$, we first stop the martingale at a prescribed variance level. The stopping index can be random.

\begin{lemma}[Clock comparison]\label{clock}
Let~$X_i$ be square-integrable martingale differences with~$v_i\le1$ and~$V_n=T>0$ almost surely, where~$T$ is deterministic. For~$0\le q<T$ set
\begin{equation*}
 \tau(q)=\min\{i:V_i>q\},\qquad Z_q=L_{\tau(q)-1}\,.
\end{equation*}
Assume that~$W_1(Z_q,\sqrt qG)\le D$ for all such~$q$. Suppose that~$J$ satisfies, for~$1\le t\le s\le t+1$,
\begin{equation}\label{Jbound}
 \|J(t,\cdot)\|_\infty\le K/t,\quad
 \Lip(J(t,\cdot))\le Kt^{-3/2},\quad
 \|J(t,\cdot)-J(s,\cdot)\|_\infty\le K(s-t)t^{-2}\,.
\end{equation}
For~$1\le A\le T+1$ and~$1\le h\le T+1$,
\begin{equation}\label{replace}
 \E\sum_{i:t_i<A}v_i J(t_i,L_{i-1})
 =\int_1^A\E J(t,\sqrt T G)\dd t
   +O\big(1+\log h+D/\sqrt h\big)\,.
\end{equation}
If in addition~$|X_i|\le1$ and~$\sum_i|m_i|\le B$ almost surely, we may take~$D=K\sqrt{1+\log(1+B)}$.
\end{lemma}

\begin{proof}
Set~$Z_T=L_n$ at the endpoint. On each path we have~$Z_{T+1-t}=L_{i-1}$ for~$t_i<t<t_{i-1}$. Replacing the sum by~$\int_1^A J(t,Z_{T+1-t})\dd t$ costs at most~$K\sum_i v_i^2 t_i^{-2}+K=O(1)$ by~\eqref{Jbound} and~\eqref{partition}. The extra constant covers the one possible interval containing~$A$ in its interior.

On~$[1,\min(h,A)]$ both integrands in the comparison are bounded by~$K/t$. For~$h\le t\le A$, replacing~$Z_{T+1-t}$ by~$\sqrt{T+1-t}G$ costs at most~$KD\int_h^\infty t^{-3/2}\dd t$ after integration. Coupling both Gaussian variables with the same~$G$ bounds the cost of changing the variance to~$T$ by
\begin{equation*}
 K\int_1^{T+1}t^{-3/2}
 \frac{t-1}{\sqrt T+\sqrt{T+1-t}}\dd t\le K'
\end{equation*}
for~$T\ge1$. For~$T<1$ the interval has length~$T$ and the change in standard deviation is at most~$\sqrt T$. This proves~\eqref{replace}.

For the last assertion, retain~$X_i\1_{\{V_i\le q\}}$. The indicators are predictable, and the sum of these differences is~$Z_q$. After the original filtration append a fresh fair sign times~$\sqrt{q-V_{\tau(q)-1}}$. This amplitude is at most one because~$V_{\tau(q)}>q$ and~$v_{\tau(q)}\le1$. The enlarged array has total predictable variance~$q$ and still satisfies the bound on~$\sum_i|m_i|$. Apply~\eqref{budgetW} and remove the appended step at cost at most one. If~$q=0$, the retained sum vanishes almost surely.
\end{proof}

\begin{proposition}[Sharp reduction]\label{reduce}
As~$M\to\infty$ one has
\begin{equation}\label{reduced}
 \D_n(T)=\tfrac16\Hh(T,M)+O(1+\log\log M)\,.
\end{equation}
For~$p=T/n\in(0,1)$ and~$T\to\infty$,
\begin{equation}\label{unitreduce}
 \D_n^{\mathrm{eq}}(T)=\tfrac{1-p}{6}\Hh(T,T)+O(1+\log\log T)\,.
\end{equation}
The constants are absolute.
\end{proposition}

\begin{proof}
Take~$J=|u_{xx}|$, which satisfies~\eqref{Jbound} by~\eqref{smooth}. The terms of~\eqref{taylor} with~$t_i\ge M$ have total absolute value at most~$K\sum_i|m_i|/M\le K$. For the other terms use~$|m_i|\le v_i$ and~\eqref{replace} with~$A=B=M$ and~$h=\log M$. Then~$D/\sqrt h=O(1)$, proving the upper bound in~\eqref{reduced}.

For the lower bound we want~$|m_i|/v_i$ close to one on as many scales as possible. Choose~$m=\lfloor M\rfloor$ and~$v=1/\log M$. Use~$n-m$ symmetric steps of variance~$(T-mv)/(n-m)$, which belongs to~$[0,1]$ since~$m\le T$ and~$m\le n-T$. For any given~$g$, use the law~\eqref{coin} with this~$v$ for the final~$m$ steps, with the predictable sign from~\eqref{adapt} and~$t_i=1+(n-i)v$. The leading term of~\eqref{taylor} then equals
\begin{equation*}
 \frac{1-v}{6}\E\sum_{i:t_i<1+mv} v_i J(t_i,L_{i-1})\,.
\end{equation*}
Apply~\eqref{replace} with~$A=1+mv$, $B=M$ and~$h=\log M$. For large~$M$ we have~$1+mv\le M$. The omitted integral from~$1+mv$ to~$M$ is at most~$K\log(M/(1+mv))=O(1+\log\log M)$, and the factor~$1-v$ costs at most~$Kv\log M=O(1)$. Since the array can be chosen separately for each~$g$, we may now take the supremum over~$g$.

For equal variances,~\eqref{skew} gives~$|m_i|\le(1-p)v_i$, and~\eqref{coin} realizes equality with either sign at every step. Apply~\eqref{replace} with~$A=T+1$, $B=T$ and~$h=\log T$ and discard the final unit of integration at bounded cost. This proves~\eqref{unitreduce}.
\end{proof}

\section{The periodic variational problem}\label{harmonic}

It remains to prove that
\begin{equation}\label{heatlimit}
 \Hh(T,A)=\left(\sqrt{2\beta/\pi}+o(1)\right)\sqrt{\log A}
 \quad\text{as } A\to\infty,\quad T\ge A\,.
\end{equation}
In~\eqref{functional} the same test must serve at every scale. By duality, we can instead choose a bounded function at each scale and take the absolute value after summing the outputs. We first estimate the second moment of this sum on the circle. To recover its absolute first moment we use a martingale generated by the binary digits of a uniform point on an interval.

\subsection{Periodic energy}

For a real control~$|a|\le1$ on the line or the circle, write
\begin{equation*}
 Y_t=K_t a_t,\qquad H_b(a)=\int_{4^{-b}}^1 Y_t\dt\,.
\end{equation*}
Gaussian differentiation bounds~$Y_t$ and its derivative. The primitive~$t\partial_xP_ta_t$ has supremum norm at most~$K\sqrt t$, so for every interval~$I$ we have
\begin{equation}\label{kernel}
 \|Y_t\|_\infty\le K,\quad \|Y_t'\|_\infty\le Kt^{-1/2},\quad
 \left|\int_I Y_t(x)\dd x\right|\le K\sqrt t\,.
\end{equation}
We identify periodic functions with their extensions to the line.

\begin{lemma}[Growth of the periodic energy]\label{torus}
We have~$B_b=\beta b\log 4+O(1)$ and
\begin{equation}\label{betabounds}
 \frac{32}{\pi^2\log 16}\left(\frac{15}{16}\right)^2
                 16^{-2/15}\ \le\ \beta\ \le\ 1\,.
\end{equation}
\end{lemma}

\begin{proof}
On~$\T$, Parseval's identity gives
\begin{equation*}
 \int_0^\infty\|K_t h\|_2^2\dt=\|h-\textstyle\int_{\T}h\|_2^2\,.
\end{equation*}
Indeed, $\int_0^\infty(t\lambda^2)^2e^{-t\lambda^2}\dt=1$ for each nonzero angular frequency~$\lambda$. Pair~$H_b(a)$ with any unit vector~$h\in L^2(\T)$. Self-adjointness of~$K_t$ and Cauchy--Schwarz give
\begin{equation*}
 |\langle H_b(a),h\rangle|
 \le\left(\int_{4^{-b}}^1\|a_t\|_2^2\dt\right)^{1/2}
     \left(\int_0^\infty\|K_th\|_2^2\dt\right)^{1/2}
 \le\sqrt{b\log 4}\,.
\end{equation*}
Hence~$B_b\le b\log 4$.

To prove superadditivity, concatenate controls~$a^{(1)}$ and~$a^{(2)}$ for~$b$ and~$c$ levels. Keep~$a^{(1)}$ on~$[4^{-b},1]$ and use~$\pm a^{(2)}_{4^bt}(2^b x)$ on~$[4^{-b-c},4^{-b})$. Gaussian scaling gives the combined output
\begin{equation*}
 H_b(a^{(1)})(x)\pm H_c(a^{(2)})(2^b x)\,.
\end{equation*}
The dilation preserves the periodic~$L^2$ norm, and we may choose the sign to make the cross term nonnegative. Taking suprema gives~$B_{b+c}\ge B_b+B_c$. It follows that~$B_b/(b\log 4)\to\beta$.

For the reverse estimate we need a bound on the effect of periodization that is uniform in the number of levels. Restrict a line control to~$[0,1)$ and extend it periodically. Write~$\widetilde Y_t$ for the resulting output and~$e_t=Y_t-\widetilde Y_t$. For~$0<t\le1$,
\begin{equation}\label{collar}
 \|e_t\|_{L^1(0,1)}\le K\sqrt t,\quad
 \|e_t'\|_{L^1(0,1)}\le K,\quad
 \|e_t\|_{L^2(0,1)}\le Kt^{1/4}\,.
\end{equation}
To see this, let~$p_t$ denote the centered Gaussian density of variance~$t$ and~$k_t=t\partial_{xx}p_t$. Scaling gives
\begin{equation*}
 \int_\R |z|\,|k_t(z)|\dd z\le K\sqrt t,\qquad
 \int_\R |z|\,|k_t'(z)|\dd z\le K\,.
\end{equation*}
At displacement~$z$, the set of~$x\in[0,1)$ with~$x-z\notin[0,1)$ has length at most~$|z|$. The two controls agree on the interval, which proves the first two bounds in~\eqref{collar}. The third follows from~$\|e_t\|_\infty\le K$. In particular the two integrated outputs differ by~$O(1)$ in~$L^2(0,1)$.

We need the stronger assertion that their \emph{squared} norms differ by~$O(1)$. For~$Z_s$ equal to either~$Y_s$ or~$\widetilde Y_s$,
\begin{equation*}
 \left|\int_0^1 e_t Z_s\dd x\right|\le K\min(\sqrt t,\sqrt s)\,.
\end{equation*}
The~$\sqrt t$ bound follows from~\eqref{collar}. For the~$\sqrt s$ bound, integrate by parts against a primitive of~$Z_s$ of size~$K\sqrt s$. Both endpoint terms are bounded by~$K\sqrt s$, and~$\|e_t'\|_1\le K$ controls the integral. The bound is integrable, since
\begin{equation*}
 \int_0^1\int_0^1\min(\sqrt t,\sqrt s)\,\frac{\mathrm ds}{s}\dt=8\,.
\end{equation*}
We can therefore integrate the identity~$Y_tY_s-\widetilde Y_t\widetilde Y_s=e_tY_s+\widetilde Y_t e_s$ to obtain
\begin{equation}\label{localB}
 \int_0^1 |H_b(a)|^2\dd x\le B_b+K
 \qquad\text{for every line control.}
\end{equation}

Split a periodic output of length~$b+c$ at~$4^{-b}$. The coarser part has squared norm at most~$B_b$. On each interval of length~$2^{-b}$, rescaling space by~$2^b$ and time by~$4^b$ identifies the finer part with a line output of length~$c$. By~\eqref{localB} its mean square on each such interval is at most~$B_c+K$. For~$s\le4^{-b}\le t$, integration by parts on~$\T$ gives~$|\int_\T Y_sY_t|\le K\sqrt{s/t}$ by~\eqref{kernel}. The cross term is bounded independently of~$b,c$ since
\begin{equation*}
 \int_{4^{-b}}^1\int_0^{4^{-b}}\sqrt{s/t}\,
          \frac{\mathrm ds}{s}\dt\le4\,.
\end{equation*}
Thus~$B_{b+c}\le B_b+B_c+K$. Iterating gives~$B_{mb}\le mB_b+(m-1)K$. Dividing by~$m$ and letting~$m\to\infty$ yields~$0\le\beta b\log 4-B_b\le K$.

For the numerical lower bound, set~$\lambda_j=2\pi4^j$ for~$j\ge0$ and~$d=2\log(16)/15$. On each full band~$[d/\lambda_j^2,16d/\lambda_j^2]$ contained in~$[4^{-b},1]$, take~$a_t(x)=\sgn\cos(\lambda_j x)$, ignoring shared endpoints. Take~$a_t=0$ elsewhere. These square waves have disjoint Fourier supports because only odd harmonics occur. The fundamental cosine coefficient is~$4/\pi$. After integration the magnitude of this coefficient is
\begin{equation*}
 \frac8\pi(e^{-d/2}-e^{-8d})
 =\frac8\pi\,16^{-1/15}\frac{15}{16}\,.
\end{equation*}
There are~$b/2+O(1)$ full bands, and each cosine has squared norm~$1/2$. Keeping just these coefficients in Parseval's identity and dividing by~$b\log 4$ proves~\eqref{betabounds} in the limit. By~\eqref{kappa}, this gives~$0.1120<\kappa<0.1330$.
\end{proof}

\subsection{Absolute first moments on dyadic intervals}

Let~$A_N^{\mathrm{line}}$ be the supremum of~$\int_0^1|H_N(a)|\dd x$ over line controls, and let~$A_N^{\mathrm{per}}$ be the corresponding supremum over~$1$-periodic controls. The next lemma explains the Gaussian factor in~\eqref{kappa}.

\begin{lemma}[Absolute first moment]\label{abs}
For~$A_N=A_N^{\mathrm{line}}$ and for~$A_N=A_N^{\mathrm{per}}$,
\begin{equation*}
 \lim_{N\to\infty}\frac{A_N}{\sqrt{N\log 4}}=\sqrt{2\beta/\pi}\,.
\end{equation*}
\end{lemma}

\begin{proof}
On~$[0,1)$ with uniform probability let~$E_j$ average over dyadic intervals of length~$2^{-j}$. Fix an integer~$b\ge1$ and take~$N=pb$. For~$j=0,b,\ldots,(p-1)b$ put
\begin{equation*}
 U_j=\int_{4^{-(j+b)}}^{4^{-j}} Y_t\dt,\qquad
 D_j=(E_{j+b}-E_j)U_j\,.
\end{equation*}
The~$D_j$ are martingale differences for the dyadic filtration sampled every~$b$ levels. By~\eqref{kernel}, $|D_j|\le Kb$. Conditional Jensen's inequality and~\eqref{localB} on each rescaled parent interval give
\begin{equation}\label{condB}
 E_j D_j^2\le E_j U_j^2\le B_b+K\,.
\end{equation}

The block approximation has error
\begin{equation}\label{blockerr}
 \left\|H_N-\sum_j D_j\right\|_2\le K\sqrt{p+1}\,.
\end{equation}
For~$\Delta_l=E_l-E_{l-1}$, $l\ge1$,~\eqref{kernel} gives
\begin{equation*}
 \|\Delta_l Y_t\|_\infty\le K\min(2^{-l}/\sqrt t,\,2^l\sqrt t)\,.
\end{equation*}
The first bound uses the oscillation on the parent interval and the second uses cancellation on the children. Write~$R=H_N-\sum_jD_j$. If~$j<l\le j+b$, then~$\Delta_lD_j=\Delta_lU_j$, while every other~$D_k$ has zero projection at level~$l$. Integrating over the times outside the~$j$th block, we get
\begin{equation*}
 \|\Delta_l R\|_\infty
 \le K\left(\int_{4^{-j}}^1\frac{2^{-l}}{\sqrt t}\dt
       +\int_0^{4^{-j-b}}2^l\sqrt t\dt\right)
 \le K\big(2^{j-l}+2^{l-j-b}\big)\,.
\end{equation*}
The sum of the squares of these bounds is~$O(1)$ per block. For~$l>N$ we have~$\|\Delta_lR\|_\infty\le K2^{N-l}$, and~$|E_0R|\le K$ by~\eqref{kernel}. Orthogonality proves~\eqref{blockerr}.

Fix~$Q_b=B_b+K>0$ as in~\eqref{condB}. After the last block append~$\epsilon_j\sqrt{Q_b-E_jD_j^2}$ for each~$j$, using fresh independent fair signs. The amplitudes are measurable at the end of the last block. The appended sum has conditional mean zero given the dyadic blocks, so by convexity it can only increase the expected absolute value.

The enlarged martingale has total predictable variance~$pQ_b$. Divide its increments by~$L_b=\max\{Kb,\sqrt{Q_b},1\}$ to bound them by one. Applying~\eqref{budgetW} with~$B=pQ_b/L_b^2$ to the absolute value function and scaling back gives, uniformly in the control,
\begin{equation*}
 \E\left|\sum_jD_j\right|
 \le\sqrt{2pQ_b/\pi}+O_b\big(\sqrt{\log(2+p)}\big)\,.
\end{equation*}
Together with~\eqref{blockerr} this gives
\begin{equation}\label{absupper}
 \limsup_{p\to\infty}\frac{A_{pb}^{\mathrm{line}}}{\sqrt{pb\log 4}}
 \le \sqrt{\frac{2Q_b}{\pi b\log 4}}+\frac K{\sqrt b}\,.
\end{equation}

For the lower bound take a periodic control of length~$b$ whose output~$U$ satisfies~$\|U\|_2^2\ge B_b-1$. Concatenate its dilates as in Lemma~\ref{torus}, so that~$U_j(x)=U(2^jx)$. Since~$U$ has mean zero, $E_jU_j=0$. Also,~\eqref{kernel} gives~$\|U'\|_\infty\le K2^b$, hence~$\|U-E_bU\|_\infty\le K$. Orthogonality of the projection gives
\begin{equation*}
 \|E_bU\|_2^2=\|U\|_2^2-\|U-E_bU\|_2^2\ge B_b-K\,.
\end{equation*}
Now~$D_j(x)=(E_bU)(2^jx\bmod 1)$ depends only on binary digits~$j+1,\ldots,j+b$. These disjoint blocks of digits are independent and identically distributed. Consequently~$D_j$ are independent, with a common centered law of variance~$\|E_bU\|_2^2$. By the central limit theorem, $p^{-1/2}\sum_j D_j$ converges in law to~$\|E_bU\|_2G$. The second moments are bounded for fixed~$b$, so the absolute first moments converge as well. Applying~\eqref{blockerr} again yields
\begin{equation*}
 \liminf_{p\to\infty}\frac{A_{pb}^{\mathrm{per}}}{\sqrt{pb\log 4}}
 \ge\sqrt{\frac{2(B_b-K)_+}{\pi b\log 4}}-\frac K{\sqrt b}\,.
\end{equation*}

Adding fewer than~$b$ levels changes either supremum by at most~$Kb$, by~\eqref{kernel} and zero extension of controls. Let~$p\to\infty$ first and then~$b\to\infty$. Since~$A_N^{\mathrm{per}}\le A_N^{\mathrm{line}}$, Lemma~\ref{torus} and~\eqref{absupper} prove both limits.
\end{proof}

\subsection{Duality and the Gaussian weight}

\begin{proof}[Proof of~\eqref{heatlimit}]
Scale space by~$\sqrt A$ and time by~$A$. Write~$\phi_\sigma$ for the density of~$\N(0,\sigma^2)$, where~$\sigma=\sqrt{T/A}\ge1$. With~$N=\lfloor\log A/\log 4\rfloor$ we have
\begin{equation*}
 \Hh(T,A)=\sup_{|g|\le1}\int_{4^{-N}}^1
 \int_{\R}\phi_\sigma(x)|K_tg(x)|\dd x\dt+O(1)\,.
\end{equation*}
Indeed, the rescaled tests~$g(\sqrt A\,\cdot)$ still range over the unit ball of~$L^\infty(\R)$, and replacing~$1/A$ by~$4^{-N}$ costs at most~$K\log 4$ by~\eqref{kernel}.

For a fixed~$g$, the control~$a_t(x)=\sgn(K_tg(x))$ realizes the absolute value in this integral. Interchange the suprema over~$g$ and~$a$ and use symmetry of the convolution kernel. Maximizing over~$g$ then gives
\begin{equation*}
 \sup_{|a|\le1}\left\|\int_{4^{-N}}^1
                K_t(\phi_\sigma a_t)\dt\right\|_{L^1(\R)}\,.
\end{equation*}
All integrals are absolutely convergent for finite~$N$. To move the weight outside the convolution, use~$\|\phi_\sigma(\cdot-z)-\phi_\sigma\|_1\le |z|\|\phi_\sigma'\|_1$. This gives
\begin{equation*}
 \int_{4^{-N}}^1\|K_t(\phi_\sigma a_t)-\phi_\sigma K_ta_t\|_1\dt
 \le\|\phi_\sigma'\|_1
       \int_0^1\int_\R |z|\,|k_t(z)|\dd z\dt\le K\,,
\end{equation*}
uniformly in~$\sigma\ge1$, since~$\|\phi_\sigma'\|_1=\sqrt{2/\pi}/\sigma$.

Fix an integer~$1\le r<N$ and discard the first~$r$ levels at cost at most~$Kr$. On every interval of the grid of mesh~$2^{-r}$, the remaining output rescales to one of length~$N-r$ on the unit interval. Its mean absolute value is at most~$A_{N-r}^{\mathrm{line}}$. For the lower bound, start with a periodic control~$a^*$ whose value is arbitrarily close to~$A_{N-r}^{\mathrm{per}}$. Use~$a_t(x)=a^*_{4^rt}(2^rx)$ for~$4^{-N}\le t<4^{-r}$ and zero at larger times. This realizes the same mean absolute value on every cell. The upper and lower sums for~$\phi_\sigma$ on this grid differ by at most~$2^{-r}\|\phi_\sigma'\|_1$. We obtain, for all sufficiently large~$r$,
\begin{equation*}
 (1-K2^{-r}) A_{N-r}^{\mathrm{per}}
 \le\sup_a\int_\R\phi_\sigma |H_N(a)|
 \le (1+K2^{-r}) A_{N-r}^{\mathrm{line}}+Kr\,.
\end{equation*}
Divide by~$\sqrt{N\log 4}$ and let~$N\to\infty$ and then~$r\to\infty$. Lemma~\ref{abs} proves~\eqref{heatlimit} uniformly in~$\sigma\ge1$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{fixed} and~\ref{uniform}]
The asymptotic formula~\eqref{heatlimit} identifies the leading terms in Proposition~\ref{reduce}. The remainder in~\eqref{reduced} is~$o(\sqrt{\log M})$ as~$M\to\infty$, and that in~\eqref{unitreduce} is~$o(\sqrt{\log T})$ as~$T\to\infty$. This gives~\eqref{asym} and the equal-variance asymptotic. For fixed~$C>1$, both~$T$ and~$M$ are fixed positive multiples of~$n$. Equation~\eqref{scaling} and~$C(1-C^{-2})=C-C^{-1}$ give~\eqref{limits}. At~$C=1$, the bracket forces~$v_i=1$ at every step, so each conditional law is the fair sign law. The classes coincide, and~\eqref{order} applies with~$M=0$.
\end{proof}

\subsection{A single sequence at dyadic times}

The nearly optimal arrays constructed above may depend on the horizon. When the bracket is fixed at consecutive dyadic times, the earlier half of the sum contributes only a bounded amount to the expansion at the later time. This allows a recursive construction.

\begin{corollary}\label{onepath}
For every fixed~$C>1$ there exists an infinite martingale difference sequence with~$|\xi_i|\le C$ and~$\E_{i-1}\xi_i^2=1$ for all~$i$ such that
\begin{equation*}
 \lim_{j\to\infty}\frac{W_1(S_{2^j},\sqrt{2^j}G)}{\sqrt{\log(2^j)}}
   =(C-C^{-1})\kappa\,.
\end{equation*}
There also exists an infinite martingale difference sequence with~$|\xi_i|\le C$ and~$\br_{2^j}=2^j$ for all integers~$j\ge0$ for which the same limit equals~$C\kappa$.
\end{corollary}

\begin{proof}
Work with~$X_i=\xi_i/C$ and~$p=C^{-2}$. For~$n=2^j$ set~$T=pn$ and~$M=\min(T,n-T)$. In both constructions start with symmetric steps of variance~$p$ up to a dyadic time~$2^{j_0}$ large enough that~$T$ and~$M$ exceed~$e^2$ at every subsequent horizon.

For the first sequence, in the new block~$n/2<i\le n$ choose a test whose value in~\eqref{functional} is within~$1$ of~$\Hh(T,T)$. Use the two-point law of variance~$p$ with the sign from the proof of~\eqref{unitreduce}, evaluated at the actual running sum including the earlier blocks. For~$i\le n/2$ we have~$t_i\ge1+T/2$ and~$\sum_{i\le n/2}|m_i|\le T/2$. By~\eqref{smooth}, both the contribution of these earlier steps in~\eqref{taylor} and the corresponding sum with the desired signs are~$O(1)$. The lower estimate in~\eqref{unitreduce} therefore holds up to an additional bounded error.

For the second sequence take~$m=\lfloor M/2\rfloor$ and~$v=1/\log M$. Use~$n/2-m$ symmetric steps of variance~$(T/2-mv)/(n/2-m)$, followed by~$m$ steps of variance~$v$ with the sign rule from the proof of~\eqref{reduced}. Choose the test within~$1$ of the supremum in~$\Hh(T,M)$. The symmetric variance belongs to~$[0,1]$ because~$m\le\min(T/2,(n-T)/2)$. The block adds~$T/2$ to the predictable variance, so~$V_n=T$. The earlier blocks again contribute only~$O(1)$, while~$\log(M/(1+mv))=O(1+\log\log M)$. This gives the lower asymptotic in~\eqref{reduced}. In both cases rescaling and applying the upper bounds of Theorem~\ref{fixed} completes the proof.
\end{proof}

\section{Nonuniform bounds on conditional third moments}\label{profile}

When each conditional variance equals one, a restriction on the third moment has a different effect at different distances from the terminal time. The relevant quantity is a sum within each dyadic range of remaining variances, followed by an~$\ell^2$ norm across ranges.

Fix~$C>1$ and deterministic bounds~$0\le\delta_i\le C-C^{-1}$. Let~$D_n(\delta)$ denote the supremum of the \emph{unscaled} distance~$W_1(S_n,\sqrt nG)$ over the sequences defining~$R_n^{\mathrm{unit}}(C)$ subject to~$|\E_{i-1}\xi_i^3|\le\delta_i$. Put~$d_i=n-i+1$ and
\begin{equation}\label{bins}
 I_j=\{i:2^j\le d_i<2^{j+1}\},\qquad
 a_j=\sum_{i\in I_j}\frac{\delta_i}{d_i},\qquad
 A_*=\Big(\sum_{j\ge0}a_j^2\Big)^{1/2}\,.
\end{equation}

\begin{theorem}[Nonuniform third moments]\label{skewprofile}
Uniformly in~$n$ and the admissible bounds~$\delta_i$,
\begin{equation*}
 D_n(\delta)\asymp_C 1+A_*\,.
\end{equation*}
If~$\delta_i=\delta$ for all~$i$, the worst normalized distance has order~$(1+\delta\sqrt{\log(1+n)})/\sqrt n$, uniformly in~$\delta$. If each~$I_j$ contains at most a fixed number of indices with~$\delta_i>0$, the normalized order is~$n^{-1/2}$.
\end{theorem}

\begin{proof}
For the upper bound we use Lemma~\ref{expand} with~$X_i=\xi_i$, $T=n$ and~$A=C$, so that~$t_i=d_i$. Put~$J=u_{xx}^2$ and~$h_d=\E J(d,S_{n-d})$ for~$1\le d\le n$. The energy estimate gives~$\sum_d d h_d\le K_C$. We need the stronger estimate
\begin{equation}\label{maxbin}
 \sum_{j:I_j\ne\varnothing}\max_{i\in I_j} d_i^2 h_{d_i}\le K_C\,.
\end{equation}
To pass from averages to maxima, note that~$\mathcal LJ=u_{xxx}^2\ge0$. For~$d\ge2$, apply~\eqref{JT} from~$(d,S_{n-d})$ to~$(d-1,S_{n-d+1})$. By~\eqref{smooth},
\begin{equation*}
 \|J_{xxx}(t,\cdot)\|_\infty\le Kt^{-7/2},\qquad
 \|J_{tt}(t,\cdot)\|_\infty\le Kt^{-4}\,.
\end{equation*}
It follows that~$h_d\le h_{d-1}+K_C(d-1)^{-7/2}$. Iterating down to~$r\in[\lceil d/2\rceil,d]$ gives~$h_d\le h_r+K_Cd^{-5/2}$. Averaging over these~$r$ yields
\begin{equation*}
 d^2 h_d\le K\sum_{\lceil d/2\rceil\le r\le d}r h_r+K_C d^{-1/2}\,.
\end{equation*}
For~$2^j\le d<2^{j+1}$ the sum on the right involves only ranges~$j-1$ and~$j$. After taking the maximum on each range, every~$rh_r$ is thus counted at most twice, and the errors sum to at most~$K_C\sum_j2^{-j/2}$. The case~$d=1$ follows directly from~\eqref{smooth}. This proves~\eqref{maxbin}. By~\eqref{taylor} and Cauchy--Schwarz, the absolute discrepancy is bounded by
\begin{equation*}
 K_C+\tfrac16\sum_{j:I_j\ne\varnothing}
 a_j\max_{i\in I_j} d_i\sqrt{h_{d_i}}\le K_C(1+A_*)\,.
\end{equation*}

For the lower bound, fix a large integer~$L$ to be chosen in terms of~$C$. Discard the ranges with~$2^j<L$ or~$2^{j+1}>n/2$. This reduces the norm by at most~$K_{C,L}$ because~$a_j\le C$ and the number of discarded nonempty ranges is bounded in terms of~$L$. Keep one residue class of~$j$ modulo four carrying at least one quarter of the remaining squared norm. If~$J_*$ indexes the retained nonempty ranges, then
\begin{equation*}
 \Big(\sum_{j\in J_*}a_j^2\Big)^{1/2}\ge (A_*-K_{C,L})/2\,.
\end{equation*}
If~$J_*$ is empty, the fair sign example below suffices. Otherwise, set~$\lambda_j=2^{-j/2}$ and~$b_j=a_j$ for~$j\in J_*$. With~$P=2\pi/\min_{j\in J_*}\lambda_j\le2\pi\sqrt n$, each frequency is a power of four times~$2\pi/P$. Take~$g$ and~$f$ as in Section~\ref{lacunary}.

At step~$i$ choose~$r_i\in[1,C]$ satisfying~$r_i-r_i^{-1}=\delta_i$. Multiply a fresh variable taking~$r_i,-1/r_i$ with probabilities~$1/(1+r_i^2),r_i^2/(1+r_i^2)$ by the predictable sign of~$u_{xx}(d_i,S_{i-1})$. Its conditional variance is one, and its contribution to the leading sum in~\eqref{taylor} is~$\delta_i|u_{xx}(d_i,S_{i-1})|/6$. We may thus keep only the selected ranges. With~$S_{i-1}$ replaced by~$\sqrt{n-d_i}G$, their contribution is at least
\begin{equation*}
 k\sum_{j\in J_*}a_j\big|\langle g\cos(\lambda_j\,\cdot)\rangle_P\big|
 \ge k'A_*-K_{C,L}\,.
\end{equation*}
Here the first inequality follows from~\eqref{Fourierlower} and Gaussian averaging, since~$n-d_i\ge n/2$ and~$1\le d_i\lambda_j^2<2$. The second follows from~\eqref{lacun}, with~$k'>0$ absolute.

To bound the cost of replacement, apply the upper estimate just proved to the first~$i-1=n-d$ steps, where~$d=d_i$. An earlier index~$k<i$ now has distance~$e=d_k-d$. In a range~$2^\ell\le e<2^{\ell+1}$ with~$2^\ell<d$, the new sum of~$\delta_k/e$ is at most~$C$. There are at most~$1+\log_2d$ such ranges. In every other range we have~$e\le d_k=e+d\le2e$, so the new sum is at most~$2(a_\ell+a_{\ell+1})$. Taking the~$\ell^2$ norm gives
\begin{equation*}
 W_1(S_{i-1},\sqrt{n-d}G)
 \le K_C\big(1+\sqrt{\log(1+d)}+A_*\big)\,.
\end{equation*}
By~\eqref{smooth}, the total cost is at most
\begin{equation*}
 K_C\sum_{d\ge L} d^{-3/2}\big(1+\sqrt{\log(1+d)}+A_*\big)
 \le K_C L^{-1/2}\big(1+\sqrt{\log(1+L)}+A_*\big)\,.
\end{equation*}
Choose~$L$ large enough in terms of~$C$ that~$K_C L^{-1/2}\le k'/2$. We obtain~$D_n(\delta)\ge k'A_*/2-K_C$. Independent fair signs satisfy every profile and give a constant lower bound by the lattice test in Section~\ref{lacunary}. This proves the two-sided estimate.

For a constant bound~$\delta$, each full range in~\eqref{bins} contributes~$a_j\asymp\delta$, and the number of full ranges is comparable to~$\log(1+n)$. With at most~$m$ allowed indices per range we have~$a_j\le mC2^{-j}$. These estimates give the two normalized orders.
\end{proof}

\section{Third moments and random predictable variance}\label{third}

A bound on the conditional third absolute moment allows unbounded jumps. Under the moment condition of Fan and Su~\cite[Corollary~2.6(ii) of the preprint]{FS} at exponent three, the square root of the logarithm still suffices. For random total predictable variance we retain the fluctuation term of Guo~\cite[Theorem~5(i) of the preprint]{Guo}.

\begin{samepage}
\begin{theorem}[Random predictable variance]\label{thirdthm}
Let~$(Z_i,\mathcal F_i)_{i=1}^n$ be square-integrable real martingale differences and put~$w_i=\E_{i-1}Z_i^2$ and~$W=\sum_i w_i$. Suppose that~$0<\eta\le1$ and
\begin{equation}\label{thirdhyp}
 \E_{i-1}|Z_i|^3\le\eta\,w_i\qquad\text{for every }i\,.
\end{equation}
Then, for an absolute constant~$K$,
\begin{equation}\label{randomresult}
 W_1\left(\sum_i Z_i,G\right)\le K\left(
 \eta\sqrt{\log(e/\eta)}+\E\sqrt{|W-1|}\right)\,.
\end{equation}
In particular, the estimate holds when~$|Z_i|\le\eta$. The first term is optimal in order as~$\eta\downarrow0$, even when~$W=1$ and the increments are bounded by~$\eta$.
\end{theorem}
\end{samepage}

\subsection{Deterministic total variance}

\begin{proof}[Proof of Theorem~\ref{thirdthm} when~$W=1$]
Set~$X_i=Z_i/\eta$ and~$T=\eta^{-2}$. Then~$V_n=T$ and~$\E_{i-1}|X_i|^3\le v_i$, so~$v_i^{3/2}\le v_i$ by conditional Jensen's inequality. In particular~$v_i\le1$. We first work with any deterministic~$T\ge0$ and any array satisfying this scaled moment condition, since we will need the resulting bound for stopped sums.

\emph{The Taylor remainder.}
The expansion in~\eqref{taylor} used fourth moments. Here we expand only to second order and estimate the remainder at every possible jump size. For a~$1$-Lipschitz~$f$ write~$f_t(x)=P_tf(x)$ and~$u(t,x)=\partial_x f_t(x)$. Define
\begin{equation*}
 J(t,x)=\sup_{z\ne0}
 \frac{|f_t(x+z)-f_t(x)-z u(t,x)-\tfrac12 z^2 u_x(t,x)|}{|z|^3}\,.
\end{equation*}
The supremum can be restricted to nonzero rational~$z$, so~$J$ is measurable. Taylor's integral formula expresses the quotient as
\begin{equation*}
 \left|\int_0^1 \frac{(1-r)^2}{2}\,u_{xx}(t,x+rz)\dd r\right|\,.
\end{equation*}
By~\eqref{smooth}, the integral before the absolute value is bounded by~$K/t$ and its space and time derivatives by~$Kt^{-3/2}$ and~$Kt^{-2}$, uniformly in~$z$. Taking absolute values and suprema preserves the bounds in~\eqref{Jbound}. The conditional spatial remainder is at most~$J(t_i,L_{i-1})\E_{i-1}|X_i|^3$. The time remainder is~$O(v_i^2t_i^{-3/2})$ as in Lemma~\ref{expand}. Telescoping and removing the extra Gaussian gives
\begin{equation}\label{thirdtaylor}
 |\E f(L_n)-\E f(\sqrt T G)|
 \le K+\E\sum_i v_i J(t_i,L_{i-1})\,.
\end{equation}

Since~$J\le K/t$ and~$\sum_i v_i/t_i\le2\log(1+T)$,~\eqref{thirdtaylor} first gives~$W_1(L_n,\sqrt TG)\le K\log(2+T)$. The array stopped and completed at level~$q$ in Lemma~\ref{clock} still satisfies the scaled third moment condition, because the appended sign has amplitude at most one. The preliminary estimate with total variance~$q$, followed by removal of that sign, allows us to take~$D=K\log(2+T)$ in~\eqref{replace}.

For large~$T$, choose~$A=1+T$ and~$h=\log^2(2+T)$. The error in~\eqref{replace} is~$O(1+\log\log(2+T))$, and the integral over~$[T,T+1]$ is bounded. Cauchy--Schwarz gives
\begin{equation*}
 \int_1^T\E J(t,\sqrt TG)\dd t
 \le\sqrt{\log T}\left(\int_1^T t\,P_T\big(J(t,\cdot)^2\big)(0)\dd t\right)^{1/2}\,.
\end{equation*}
To obtain the asserted rate, it suffices to prove
\begin{equation}\label{Jenergy}
 \int_1^T t\,P_T\big(J(t,\cdot)^2\big)(0)\dd t\le K\,.
\end{equation}

\emph{An integrated heat estimate.}
Put~$u_s=u(s,\cdot)$, and let~$H_s$ and~$\Psi_s$ be given by
\begin{equation*}
 H_s=|u_s'|^2+s|u_s''|^2,\qquad \Psi_s=2u_s^2+s|u_s'|^2\,.
\end{equation*}
By~\eqref{potential}, $\mathcal L\Psi_s=H_s$ and~$0\le\Psi_s\le2$. Since~$\partial_s(P_{R-s}\Psi_s)=-P_{R-s}H_s$, integrating from~$\epsilon$ to~$R$ and then letting~$\epsilon\downarrow0$ by monotone convergence gives the first bound below. The second follows from~\eqref{smooth}.
\begin{equation}\label{continuous}
 \int_0^R P_{R-s}H_s(0)\dd s\le 2,\qquad
 \|H_s\|_\infty\le K/s\,.
\end{equation}

\emph{Control of all jump sizes.}
We claim that
\begin{equation}\label{maj}
 t J(t,x)^2\le K\sum_{j\ge0}4^{-j}P_{4^jt}H_{t/2}(x)\,.
\end{equation}
For~$|z|\le\sqrt t$, use the integral formula for the quotient. Whenever~$|y|\le\sqrt t$, the semigroup property and Jensen's inequality give
\begin{equation*}
 |u_t''(x+y)|^2\le P_{t/2}(|u_{t/2}''|^2)(x+y)
 \le K P_t(|u_{t/2}''|^2)(x)\,.
\end{equation*}
Indeed, $p_{t/2}(w-y)\le Kp_t(w)$ for the centered Gaussian densities of the indicated variances. Since~$t|u_{t/2}''|^2\le 2H_{t/2}$, the term~$j=0$ in~\eqref{maj} controls these jumps.

For~$2^j\sqrt t\le |z|<2^{j+1}\sqrt t$ with~$j\ge0$, use the integral remainder after the linear term. The quotient is at most
\begin{equation*}
 \frac{K}{|z|}\left(|u_t'(x)|+
                \int_0^1|u_t'(x+rz)|\dd r\right)\,.
\end{equation*}
Square this bound and use Jensen's inequality, first in~$r$ and then in~$|u_t'|^2\le P_{t/2}|u_{t/2}'|^2$. Put~$R=4^jt$. The uniform probability density on the segment from~$0$ to~$z$ is bounded by~$Kp_R$, since~$\sqrt R\le |z|<2\sqrt R$. Its convolution with~$p_{t/2}$ is at most~$Kp_{R+t/2}\le K'p_{4R}$. The separate value at~$x$ is controlled by~$p_{t/2}\le \sqrt2\,p_t$. Thus~$t$ times the squared quotient is at most
\begin{equation*}
 K4^{-j}\big(P_tH_{t/2}(x)+P_{4^{j+1}t}H_{t/2}(x)\big)\,.
\end{equation*}
Summing over~$j$ and shifting the second index proves~\eqref{maj}.

Apply~$P_T$ to~\eqref{maj} and evaluate at zero. For the~$j$th term, integrate first over~$1\le t\le4^{-j}T$ if this range is nonempty. Since~$T\le T+4^jt\le2T\le3T-t/2$, the density of variance~$T+4^jt$ is bounded by~$\sqrt3$ times that of variance~$3T-t/2$. Equation~\eqref{continuous} with~$s=t/2$ and~$R=3T$ bounds this integral by an absolute constant. On the remaining part of~$[1,T]$, the bound~$\|H_{t/2}\|_\infty\le K/t$ costs at most~$Kj\log 4$. Summing with weights~$4^{-j}$ proves~\eqref{Jenergy}.

We have proved~$W_1(L_n,\sqrt TG)\le K\sqrt{\log(2+T)}$, using the preliminary estimate for bounded~$T$. Taking~$T=\eta^{-2}$ and multiplying by~$\eta$ gives~\eqref{randomresult} when~$W=1$.
\end{proof}

\subsection{Stopping and completing the variance process}

\begin{proof}[Completion of the proof of Theorem~\ref{thirdthm}]
Let~$W_i=\sum_{k\le i}w_k$. Since~$W_i$ is~$\mathcal F_{i-1}$-measurable, the retained variables~$Z_i\1_{\{W_i\le1\}}$ and the discarded variables~$Z_i\1_{\{W_i>1\}}$ form two martingale difference arrays. By~\eqref{thirdhyp}, $w_i\le\eta^2$. Thus a step crossing level one leaves a gap of at most~$\eta^2$ just before the crossing. The variance deficit~$D$ of the retained array and the total predictable variance~$A$ of the discarded array satisfy
\begin{align*}
 0\le D&=1-\sum_{i:W_i\le1}w_i\le(1-W)_++\eta^2,\\
 0\le A&=W-1+D\le(W-1)_++\eta^2\,.
\end{align*}
Append~$\lceil\eta^{-2}\rceil$ mutually independent fair signs independent of~$\mathcal F_n$, with~$\mathcal F_n$-measurable amplitudes. Choose their squared amplitudes in~$[0,\eta^2]$ to sum to~$D$, using zeros if necessary. The completed array has predictable variance one and satisfies~\eqref{thirdhyp}. Conditionally on the original filtration, the appended sum has second moment~$D$, so its expected absolute value is at most~$\E\sqrt D$.

For the discarded sum we use the inequality~$\E|U|\le3\E\sqrt A$ for any square-integrable martingale sum~$U$ of total predictable variance~$A$. For~$y>0$, retain only increments for which the cumulative predictable variance through that step is at most~$y^2$. The retained sum equals~$U$ when~$A\le y^2$ and has second moment at most~$\E(A\wedge y^2)$. Chebyshev's inequality gives
\begin{equation*}
 \Pp(|U|>y)\le\Pp(A>y^2)+y^{-2}\E(A\wedge y^2)\,.
\end{equation*}
Integration over~$y>0$ proves the inequality, since~$\int_0^\infty(a\wedge y^2)y^{-2}\dd y=2\sqrt a$ for~$a\ge0$. The total coupling cost is therefore at most
\begin{equation*}
 3\E\sqrt A+\E\sqrt D\le3\E\sqrt{|W-1|}+4\eta\,.
\end{equation*}
Applying the deterministic result to the completed array gives~\eqref{randomresult}.

For sharpness of the first term, take~$T=\eta^{-2}$ and~$n=\lceil 2T\rceil$ in~\eqref{order}, so~$M=T$. Multiplying the increments by~$\eta$ gives~$W=1$ and jumps bounded by~$\eta$, with worst error of order~$\eta\sqrt{\log(e/\eta)}$ as~$\eta\downarrow0$.
\end{proof}

\newpage
\subsection{Sharpness of the variance term}

Guo~\cite[Proposition~10(2) and Example~22 of the preprint]{Guo} gives a lower bound for the variance term using Gaussian increments in part of the construction. We give a bounded example in which the bracket has exactly two values and the jump bound can be arbitrarily small.

Fix~$0<r\le1/2$ and~$0<\eta\le1$. Let~$U$ be the sum of~$N$ independent fair signs of size~$d=\sqrt{(1-r^2)/N}$. If~$\sin(U/r)<0$, append~$m$ independent fair signs of size~$a=\sqrt{2r^2/m}$. If~$\sin(U/r)>0$, append zeros. At a tie use an independent fair coin revealed before the second stage to select the branch. Take~$N,m$ large enough that~$d,a\le\eta$ and~$2d/r,a/r\le1$. By symmetry each branch has probability~$1/2$, so~$W$ takes the values~$1\pm r^2$ with equal probabilities. In particular~$\E W=1$ and~$\E\sqrt{|W-1|}=r$.

Write~$Z_i$ for the resulting increments. The~$1$-Lipschitz test~$x\mapsto r\sin(x/r)$ has Gaussian expectation zero. On the branch with extra signs, conditional expectation multiplies~$\sin(U/r)$ by~$\cos(a/r)^m$. Symmetry therefore gives
\begin{equation*}
 \E\left[r\sin\left(\frac{\sum_i Z_i}{r}\right)\right]
 =\frac r2\big(1-\cos(a/r)^m\big)\E|\sin(U/r)|\,.
\end{equation*}
Since~$\cos y\le e^{-y^2/2}$ for~$|y|\le1$, we have~$\cos(a/r)^m\le e^{-1}$ and
\begin{equation*}
 \E|\sin(U/r)|\ge\E\sin^2(U/r)
 =\frac{1-\cos(2d/r)^N}{2}\ge\frac{1-e^{-6}}{2}\,.
\end{equation*}
Thus the distance is at least~$(1-e^{-1})(1-e^{-6})r/4$, uniformly in~$\eta$.

\end{document}